\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{133B52}
\definecolor{sea}{HTML}{00796F}
\definecolor{brick}{HTML}{AA4927}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Detecting a local change of cluster weight at percolation},pdfauthor={Yan Ru Pei},pdfkeywords={random clusters, percolation, Monte Carlo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\R}{\mathbb R}
\newcommand{\paperhead}[1]{%
\noindent{\small\textsf{\color{sea}\textbf{MATHEMATICAL PHYSICS}\hfill 17 DECEMBER 2026}}\par
\vspace{4pt}\hrule height 0.6pt\vspace{13pt}
{\raggedright\color{ink}\Large\bfseries #1\par}
\vspace{7pt}\noindent Yan Ru Pei\quad {\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}\par\vspace{7pt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\paperhead{Detecting a local change of cluster weight at percolation}

\begin{abstract}
Start at independent fair bond percolation on the square torus of side $L$.
For fixed $t\ne0$, changing the cluster weight by a factor $\exp(t/L)$
along the self-dual curve gives a log likelihood ratio with a nondegenerate
Gaussian limit under the fair law. We prove a two-parameter version
with orthogonal cluster and bond coordinates and explicit bounds on the
limiting information. For any fixed nonzero local parameter, an observer
of the whole graph can distinguish the laws with limiting accuracy above
chance under equal priors. Every adaptive procedure reading
$o(L^2)$ edges in expectation sees asymptotically the same transcript under
both laws. Even after these queries the conditional distribution of the
normalized scores under the fair law has the original Gaussian limit. This applies to a fixed
number of macroscopic rectangle crossings. The argument uses block
approximation for the scores and a finite-sample entropy bound for the queries.
\end{abstract}

\section{Two ways to observe the same change}

Let $L\ge4$ and put $N=L^2$. The nearest-neighbour square torus
$(\mathbb Z/L\mathbb Z)^2$ has $2N$ edges. Write $M=M(A)$ for the size of
an edge set $A$ and $K=K(A)$ for the number of its connected components,
including isolated vertices. The random-cluster weight of $A$ is proportional
to $q^K v^M$, where $v=p/(1-p)$ is the bond odds. All our parameters are
positive real weights, with no integrality restriction on $q$.

Under $P_0$ the bonds are independent fair bits. Consider, for fixed
$h=(t,u)\in\R^2$, the law $P_h$ given by
\[
  q=e^{t/L},\qquad v=\sqrt q\,e^{u/L}.
\]
The first coordinate moves along the self-dual curve when $u=0$.
The second changes the log odds at fixed $q$. We use self-duality only as
a parametrization, including on the side $q<1$. Define
\[
 X=K+M/2,\qquad
 Z_L=L^{-1}(X-\E_0 X,M-N),\qquad
 W_h=\frac{dP_h}{dP_0}=\frac{\exp(h\cdot Z_L)}{\E_0\exp(h\cdot Z_L)}.
\]
Kleban and Ziff studied the cumulants of $X$ at percolation \cite{KZ}.
Hu, Chen, Izmailian and Kleban give the corresponding scaling prediction
for Potts models \cite[Eq.~(5)]{Hu}. Spatial central limit methods for
percolation are well developed \cite{Pen}. We ask how much of the resulting
likelihood signal survives when an observer chooses which edges to inspect.

\begin{theorem}\label{thm}
There is a constant $\sigma^2\in[1/4096,1/8]$ such that, for
$I=\operatorname{diag}(\sigma^2,1/2)$ and $s=\sqrt{h^\top I h}$,
\begin{enumerate}
\item Under $P_0$, $Z_L$ converges to $\mathcal N(0,I)$, with convergence of
all real Laplace transforms. Under $P_h$ its limit is $\mathcal N(Ih,I)$.
\item For the full graph, with $\Phi$ the standard normal distribution function,
\[
 \|P_h-P_0\|_{\TV}\ \longrightarrow\ 2\Phi(s/2)-1,\qquad
 \frac{1}{\E_0 W_h^2}\ \longrightarrow\ e^{-s^2}.
\]
\item Let $T$ be the pair consisting of the independent random seed and the ordered transcript
of an adaptive procedure querying $\tau$ distinct edges, with the same
rule under both laws. For every $L$,
\[
 \|\mathcal L_h(T)-\mathcal L_0(T)\|_{\TV}
 \ \le\ \frac{|t|/2+|u|}{4L}\sqrt{\E_0\tau}.
\]
If $\E_0\tau=o(N)$, the conditional law of $Z_L$ given $T$ under $P_0$
converges weakly in probability to $\mathcal N(0,I)$.
\end{enumerate}
\end{theorem}

Here total variation is the supremum of the absolute difference of event
probabilities. In the last assertion one may equivalently test against
each bounded continuous function. A sublinear query budget therefore leaves
the limiting fluctuations intact, even when the next query depends on
all previous answers.

\section{The two coordinates}

For a single edge $e$ let $D_e$ mean the value with $e$ forced open minus
that with $e$ forced closed. We have
\[
 D_eX=\tfrac12-\mathbf 1\{\text{the endpoints are disconnected without }e\}.
\]
Since each Bernoulli coordinate is fair, the variance tensorization bound
$\Var_0 F\le\frac14\sum_e \E_0(D_eF)^2$ gives $\Var_0 X\le N/8$.
This bound follows by expanding in the orthonormal products of signs
$\xi_e=2\mathbf 1_{\{e\in A\}}-1$. Each nonconstant squared coefficient
is counted on the right as many times as its degree.

For a lower bound take the east and north edges $e,f$ out of a vertex.
Condition on every other edge. The mixed difference $D_eD_f K$ is
nonnegative, since opening $f$ can only reduce the merging effect of $e$.
It equals one if the other two edges at the vertex are closed and the
two remaining edges of the north-east unit square are open. This event
has probability $1/16$. Hence
$\E_0[X\xi_e\xi_f]=\E_0[D_eD_f K]/4\ge1/64$. The $N$ distinct pairs
give orthogonal products, proving $\Var_0 X\ge N/4096$.

To control the covariance, put a dual edge in $A^*$ just when its primal
edge is absent. The cycle space of $A$ over $\mathbb F_2$ has dimension
$M-N+K$. The subspace consisting of boundaries of face sets has dimension
$K(A^*)-1$. Indeed, a face indicator must agree across every absent primal
edge, and the boundary map kills precisely the constants. In the full
torus the cycle space has dimension $N+1$ and the boundary space dimension
$N-1$. Restricting the quotient map to cycles supported in $A$ gives
\[
 0\le M-N+K-(K(A^*)-1)\le 2.
\]
Consequently $|X(A)-X(A^*)|\le1$. The dual fair graph has the primal
law up to relabelling and $M(A^*)=2N-M(A)$. Thus
$2\Cov_0(X,M)=\Cov_0(X(A)-X(A^*),M)$ is $O(L)$, since
$\Var_0 M=N/2$. The cross term vanishes after division by $N$.

\section{Block approximation and likelihood}

Tile a corner of the torus by $\lfloor L/b\rfloor^2$ disjoint squares
of $b$ by $b$ vertices, for fixed $b\ge 3$. Retain only edges internal to
one of these squares. In the resulting graph count all remaining vertices
as isolates. Denote the resulting statistics by $X_b,M_b$ and define
$Z_{L,b}$ by centering each at its own mean and dividing by $L$.

\begin{lemma}
$\displaystyle \lim_{b\to\infty}\limsup_{L\to\infty}
 \E_0|Z_L-Z_{L,b}|^2=0$.
\end{lemma}
\begin{proof}
Fix $1\le r<b/3$. There are at most $C(N(r+1)/b+Lb)$ deleted edges or
edges with an endpoint within distance $r$ of a block boundary. On these
edges the coordinate differences of $X-X_b$ and $M-M_b$ are bounded by one.
Elsewhere $D_e(M-M_b)=0$. For $D_e(X-X_b)$ to be nonzero the endpoints
must be connected without $e$ in the full graph but disconnected within the
block. A connecting path must therefore leave the block. In particular,
one specified endpoint reaches distance $r$ in the maximum norm inside its
local square, an event with probability at most
$\pi(r)=\Pp_{1/2}^{\mathbb Z^2}(0\leftrightarrow\partial[-r,r]^2)$.
For fixed $r$ and large $L$ this local square embeds without identification.

By variance tensorization the mean square in question is at most
$C'((r+1)/b+b/L+\pi(r))$. First let $L$, then $b$, then $r$ tend to infinity.
The final term vanishes by absence of an infinite cluster at $1/2$
\cite{Harris,Kesten}.
\end{proof}

For fixed $b$ the centered block contributions are independent and identically
distributed, so the ordinary central limit theorem gives a Gaussian limit
for $Z_{L,b}$ with covariance $I_b$ equal to the one-block covariance
divided by $b^2$. For each vector $a$, the difference between the standard
deviations of $a\cdot Z_L$ and $a\cdot Z_{L,b}$ is bounded by
$|a|\|Z_L-Z_{L,b}\|_2$. Thus $\sqrt{a^\top I_b a}$ is Cauchy as $b$ grows,
and its limit is also the limiting standard deviation of $a\cdot Z_L$.
Section 2 identifies the resulting matrix as $I$ with the stated bounds.
Testing with bounded Lipschitz functions and using the lemma transfers
the Gaussian limit to $Z_L$.

Exposing the independent edges in order gives martingale increments of
conditional range at most $(|t|/2+|u|)/L$ for $h\cdot Z_L$. The exponential
bound for a centered variable of range length $d$ is $\exp(d^2/8)$ at
unit argument. Indeed the second derivative of its log moment generating
function is a tilted variance at most $d^2/4$. Iteration gives
\[
 \E_0 e^{h\cdot Z_L}\le \exp\big((|t|/2+|u|)^2/4\big).
\]
Applying this also at multiples of $h$ yields uniform integrability at
each fixed tilt. The likelihood therefore converges under $P_0$ to
$\exp(sG-s^2/2)$ for $G$ standard normal, with convergence of second moments.
Exponential tilting of the joint Gaussian gives the stated shifted law.
Finally $\E_0(W_h-1)_+$ equals the full total variation distance.
Integrating the limiting positive part over $G>s/2$ proves the formula
when $s>0$, and $s=0$ is immediate.

\section{What an adaptive observer can detect}

Conditional on all other bonds the odds at a queried edge are either $v$
or $v/q$, according as its endpoints are connected or disconnected in
the remaining graph. Conditioning instead on the past averages the
probabilities. Hence the conditional log odds stay between
$\pm d$, where $d=(|t|/2+|u|)/L$. Under the fair law every fresh answer
has probability $1/2$. Its relative entropy against a Bernoulli law of
log odds $z$ equals $\log\cosh(z/2)\le z^2/8$. The chain rule, padding
after stopping by deterministic symbols, yields
\[
 D(\mathcal L_0(T)\Vert\mathcal L_h(T))\le d^2\E_0\tau/8.
\]
The random seed contributes zero and, given the past and seed,
the choice of edge contributes zero. Pinsker's inequality gives the bound.

For $\E_0\tau=o(N)$, the restricted likelihood $\E_0[W_h\mid T]$
converges to one in $L^1(P_0)$ since its mean absolute deviation is twice
the transcript distance. It follows that
\[
 \E_0[\exp(h\cdot Z_L)\mid T]\longrightarrow\exp(h^\top I h/2)
 \quad\text{in }L^1(P_0).
\]
From any subsequence extract a further subsequence with almost sure
convergence for every rational vector $h$ (realize the experiments on a
common product space). The bounds at the positive and negative integer
coordinate vectors and their multiples give tightness and uniform
integrability of every fixed rational exponential, by bounding its square
by a finite sum of coordinate exponentials. Every weak limit thus has the
Gaussian Laplace transform on the rationals and, by continuity, everywhere.
Uniqueness proves the conditional assertion.

\paragraph{Crossings.}
For an embedded lattice rectangle with both sides of order $L$, explore
the union of open clusters touching its left side, inside the rectangle.
This decides a left-to-right crossing. At most $O(rL)$ edges lie within
distance $r$ of the starting side. Each queried edge farther away has an
endpoint connected to that side and hence reaching distance at least $r-1$.
For fixed $r$ and large $L$ its query probability is at most $2\pi(r-1)$.
The expected query count is $o(N)$ by the same two-limit argument.
A fixed list of such queries, reusing answers, gives the same conclusion
for their joint crossing vector. No crossing scaling limit is needed.

\paragraph{Reweighting.}
The reciprocal second moment is the population counterpart of the
normalized Kish fraction for independent fair graphs. For $u=0$ its
limit equals $1/2$ at $|t|=\sqrt{\log 2}/\sigma$. This concerns a single
base point $q=1$. It gives no mixing bound or Gaussian theorem at fixed
$q>1$.

\paragraph{AI assistance.} OpenAI Codex contributed to the argument and
drafting. A separate AI review checked the proof.

\end{document}